\documentclass[11pt,reqno,a4paper]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Only the Cusps Survive: All Torsion Packets on Fermat Curves of Degree at Least Four},pdfauthor={Kevin Cui},pdflang={en-US}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\bfseries\fontsize{16}{20}\selectfont
  \@title\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\ii}{\mathrm i}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}

\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Fr}{\operatorname{Fr}}

\newcommand{\eps}{\varepsilon}

\theoremstyle{plain}
\newtheorem{conjecture}{Conjecture}
\title[Only the Cusps Survive: Torsion Packets on Fermat Curves]{Only the Cusps Survive: All Torsion Packets on Fermat Curves of Degree at Least Four}
\author{Kevin Cui}
\date{}
\begin{document}

\begin{abstract}
Can two noncuspidal points on a Fermat curve $X^d+Y^d+Z^d=0$ ever differ by a torsion point in the Jacobian, forming a hidden torsion packet disjoint from all $3d$ cusps? Over any algebraically closed field of characteristic zero, we prove that the answer is no for every degree $d\ge4$: the cuspidal set $\Sigma_d$ is the unique nonsingleton torsion packet of $C_d$, and every distinct pair of cusps has difference of exact order $d$. Allowing both endpoints to vary freely, the proof bypasses rigid $p$-adic integration and also reproves the cuspidal packet theorem of Coleman, Tamagawa, and Tzermias. An elementary multiplicity-one Galois scalar action and short plane linear systems first force the torsion order to divide $\mathrm{lcm}(2,d)$ for $d\ge6$; we then rule out pole order $2d$ uniformly for all $d\ge9$ via Wronskian and B\'ezout contact bounds, settle degree $7$ by seven determinants modulo $47$ and good reduction at $2$, and resolve degrees $5$ and $4$ via Hermitian mod-$2$ formal-group rigidity and $2$-adic elliptic projections. As a consequence, every full generalized Fermat curve $X_{m,d}$ with $m,d\ge4$ has only singleton torsion packets for every choice of distinct branch values. The finite degree-$7$ Wronskian algebra is formally verified over arbitrary characteristic-zero fields in 29 sorry-free Lean 4 modules and independently checked over $\mathbb{Q}$ in the accompanying verification scripts.
\end{abstract}
\maketitle

\section{The two-point problem}
Since Coleman's 1986 work on torsion points of Fermat curves, a basic classification question has remained open in general degree: could two noncuspidal points on $X^d+Y^d+Z^d=0$ ($d\ge4$) have torsion difference in the Jacobian, forming a hidden torsion packet disjoint from all $3d$ cusps? We prove that no such pair exists in characteristic zero for any $d\ge4$: only the $3d$ cusps form a nonsingleton torsion packet, and every full generalized Fermat cover of exponent at least four with at least four branch values has only singleton torsion packets.

To state this precisely, let $C_d$ be the smooth projective curve
\[
                  X^d+Y^d+Z^d=0
\]
over an algebraically closed field of characteristic zero. Put $\Sigma_d=C_d\cap\{XYZ=0\}$ and $J_d=\Jac(C_d)$. Two points belong to the same torsion packet if some positive integer multiple of their difference is principal. The least such multiple is the order of their difference in $J_d$.

\begin{theorem}\label{th:fermat}
Let $d\ge4$. The only nonsingleton torsion packet of $C_d$ is $\Sigma_d$. For distinct $P,Q$ in this packet the order of $[P-Q]$ is exactly $d$.
\end{theorem}

Fixing a cusp as the base point of the Abel map gives the
cuspidal packet determined by Coleman, Tamagawa and Tzermias
\cite{CTT}, following Coleman \cite{Col}. See also
\cite[Example~5 and Theorem~4.2]{Tz} and
\cite[Theorem~1.3]{BR}. Rohrlich \cite{Ro} computed the subgroup
generated by cusp differences and the relations between them.
Coleman \cite[p.~191, following Theorem~A$'$]{Col} also announced
uniqueness of the nonsingleton packet when $d\ge10$ and $d+1$
is prime, without giving the proof there. The finiteness results
of Baker and Poonen \cite{BP} leave at most finitely many pairs
to consider on each smooth plane curve of degree at least four.

The question here allows \emph{both} endpoints to vary. One must
exclude an additional packet disjoint from every cusp, in every
degree $d\ge4$. We give the argument for the cuspidal packet as
well, so the proof does not need its prior classification.

A function with its only zero at $P$ and its only pole at $Q$ exists exactly for these pairs. At the points of $\Sigma_d$ a tangent line has contact order $d$. Ratios of tangent lines realize the minimum order. All other such functions, up to scalars, are positive powers of the minimum one in the appropriate orientation.

For convenience we write the proof over $\C$. The reduction to algebraic points in Lemma~\ref{lem:basic} also gives the stated generality. Our treatment of Galois conjugates is related to the almost rational torsion arguments of Baker and Ribet \cite[Section~2]{BR}. Here we use a difference of two points, and the scalar action comes from the multiplicity-free action of the coordinate group.

\subsection{A consequence for covers with more branch values}
Choose $m$ distinct points on the line and linear forms $\ell_1,\ldots,\ell_m$ vanishing there. Write $X_{m,d}$ for the smooth curve with homogeneous coordinates $W_i$ such that the vector $(W_1^d,\ldots,W_m^d)$ belongs to the two-dimensional image of $(\ell_1,\ldots,\ell_m)$. The corresponding base coordinate is denoted by $t$. Over the complement of the branch values this is the full cover with group $(\Z/d)^m/\langle(1,\ldots,1)\rangle$. Equivalently, after sending one branch value to infinity, the affine equations are $v_i^d=t-\lambda_i$ for $1\le i<m$. Smoothness follows by the Jacobian criterion since at most one coordinate can vanish. Connectedness follows from the independent simple zeros of the $t-\lambda_i$.

\begin{corollary}\label{th:more}
If $m,d\ge4$, no two distinct points of $X_{m,d}$ have torsion difference, for any choice of the branch configuration.
\end{corollary}
\begin{proof}
Keeping just three of the coordinates gives a morphism to a curve isomorphic to $C_d$, with the three corresponding branch values as cuspidal heights. Principal divisors push forward to principal divisors. For points of different heights choose a triple avoiding the height of the first point, possible also if it is a branch value. The two images are distinct and the first is a noncusp. For points of the same height choose two nonvanishing coordinates for which the ratios between the points differ. Add any third nonvanishing coordinate. There are at least three such coordinates, and the images are distinct noncusps. Both cases contradict Theorem~\ref{th:fermat}.
\end{proof}

\section{Short divisors and scalar conjugates}

\begin{lemma}\label{lem:basic}
For a smooth plane curve of degree $d\ge4$, an effective divisor $D$ of degree at most $d-2$ has $h^0(D)=1$. An effective divisor of degree $d-1$ with $h^0(D)>1$ is contained in a line section, with multiplicities. If $P\ne Q$ on $C_d$ have torsion difference then both are algebraic over $\Q$.
\end{lemma}
\begin{proof}
By adjunction and Riemann--Roch the issue is independent conditions on forms of degree $d-3$. A divisor of length $r\le d-2$ imposes independent conditions. To separate the next condition, multiply $r-1$ lines transverse to the curve at the previous points, one for each occurrence, avoiding all other distinct support points. At a repeated point the order is exactly the number of its previous occurrences. Increase the degree by lines avoiding the divisor if necessary.

Suppose $r=d-1$ and no line contains the divisor. Take a line cutting out a subdivisor $E$ of $D$ of length at least two, maximal for this line. The restriction to $E$ imposes independent conditions. The residual $D-E$ has length at most $d-3$, hence imposes independent conditions in degree $d-4$ by the same product argument. Multiply these forms by the line. This proves independence, including when the supports overlap, by division in a local parameter.

In particular a nonzero point difference has a unique representation as an ordered pair. Otherwise one would have two distinct equivalent effective divisors of degree two. A torsion point on $J_d$ is algebraic, and the fiber of the difference map over it, if nonempty and the point is nonzero, consists of one geometric point. This proves algebraicity of the pair.
\end{proof}

On $C_d$ every noncusp has tangent contact exactly two. Indeed on $x^d+y^d+1=0$ we have $y''= (d-1)x^{d-2}/y^{2d-1}$ at such a point. Tangent lines at the cusps give the upper bound $d$ for the order of a cusp difference. Every proper divisor of $d$ is at most $d-2$, so the order is $d$ by the lemma. It suffices to exclude torsion differences between two distinct noncusps. If just one endpoint is a cusp, apply a nontrivial coordinate rotation fixing that cusp and moving the other endpoint, then subtract the two torsion differences.

\begin{lemma}[Scalars]\label{lem:scalar}
For any integer $N>0$ and $a$ prime to $N$ with $a\equiv1\bmod d$, some automorphism over $\Q(\zeta_d)$ acts on all of $J_d[N]$ as multiplication by $a$.
\end{lemma}
\begin{proof}
Write $H=\mu_d^2$ for the group scaling $X,Y$. For any prime $\ell$ its characters occur with multiplicity at most one on
\[
                V_\ell=T_\ell J_d\otimes_{\Z_\ell}\overline{\Q}_\ell.
\]
Indeed on holomorphic differentials the forms
\[
           x^{i-1}y^{j-d}\,\dd x,\qquad i,j\ge1,\quad i+j\le d-1,
\]
have characters $(i,j)$, by adjunction. The antiholomorphic characters are their inverses and the lists are disjoint. Duality gives the same multiplicity bound on homology. The complex torus description identifies the action of $H$ on the $\ell$-power torsion with that on the period lattice modulo powers of $\ell$. This compares the finite group actions and proves the claim on $V_\ell$.

Let $g$ be an absolute Galois element fixing $\Q(\zeta_d)$, and $c$ a complex conjugation. Since $g$ commutes with $H$, it acts on the line of character $\chi$ by a scalar $u_\chi$. The Weil pairing of the canonical principal polarization is $H$-invariant and nondegenerate, so it pairs this line with the inverse line. Galois equivariance gives
\[
                         u_\chi u_{\chi^{-1}}=\chi_{{\rm cyc},\ell}(g),
\]
where the right side is the $\ell$-adic cyclotomic character. As $chc^{-1}=h^{-1}$ for $h\in H$, the operator $c$ exchanges these two lines. We are extending the representation linearly over the coefficient field. Thus $gcgc^{-1}$ acts by the same scalar $\chi_{{\rm cyc},\ell}(g)$ on every line. This equality in characteristic zero holds on the integral Tate module as well, even for $\ell\mid d$.

The automorphism of the roots of unity of order $\lcm(d,N)$ given by raising to $a$ fixes the $d$th roots. Extend it to $g$ as above. Now $gcgc^{-1}$ has the required action simultaneously at all primes dividing $N$.
\end{proof}

\section{Restricting the order in degrees at least six}
Suppose $d\ge6$ and $T=[P-Q]$ is a nonzero torsion point of order $N$, with both endpoints noncuspidal. We will obtain
\begin{equation}\label{eq:bound}
                            N\mid \lcm(2,d).
\end{equation}

There is no integer $h$ satisfying
\[
 d\mid h,\qquad N\nmid h,\qquad \gcd(1+h,N)=\gcd(1-h,N)=1.
\]
Otherwise Lemma~\ref{lem:scalar} gives $(1\pm h)T=[P_\pm-Q_\pm]$, both different from $T$. Adding the two relations gives
\[
                 P_++P_-+2Q\sim Q_++Q_-+2P .
\]
These divisors must agree by Lemma~\ref{lem:basic}. Comparing at $P$ and $Q$ gives $P_+=P_-=P$ and $Q_+=Q_-=Q$, a contradiction.

If $\ell^u\parallel N$ with $u>v_\ell(d)$ and $u\ge2$, then $h=\lcm(d,N/\ell)$ would have the forbidden properties. If instead $u=1$ and $\ell\ge5$, choose a multiple of $dN/\ell$ avoiding $0,1,-1$ modulo $\ell$. This too is impossible. Hence $N\mid\lcm(d,6)$.

Suppose $3\nmid d$ and $3\mid N$. Then $3\parallel N$. Take a multiple $h$ of $dN/3$ with $h\equiv1\bmod 3$. Now $(1+h)T=[P'-Q']\ne T$ is a conjugate and
\[
                         3P'+3Q\sim3Q'+3P.
\]
The two divisors differ. For $d\ge8$ this contradicts Lemma~\ref{lem:basic}. In degree seven each must be collinear, impossible at the noncusps $P,Q$ with tangent contact two. This proves \eqref{eq:bound}.

If $N\mid d$, a function with a unique pole of order $d$ at $P$ would exist. At a noncusp, products of $d-3$ lines realize all contact orders from zero to $2(d-3)$, by taking lines avoiding the point or meeting it transversely or tangentially. In particular $d-1$ occurs. By adjunction there is a holomorphic differential of order $d-1$ at $P$. Its product with the function would have exactly one pole, simple, contrary to the residue theorem. Thus even $d\ge6$ are settled. For odd $d\ge7$ it remains to rule out $2d(P-Q)$ principal.

\section{A gap at twice the degree}\label{sec:gap}
The application above only needs odd degrees. We prove the
following uniform statement, which also covers even degrees
and makes no assumption about a second point.

\begin{proposition}\label{prop:gap}
For $d\ge9$ and $P\notin\Sigma_d$, $2d$ is a gap at $P$. Equivalently, no rational function on $C_d$ has pole divisor $2d[P]$.
\end{proposition}

\subsection{A Wronskian of low-degree forms}
Use $t=-X^d/Z^d$ and $1-t=-Y^d/Z^d$. Away from the cusps this is a local parameter up to a translation. For $e<d$ the degree-$e$ plane forms divided by $Z^e$ have basis, up to nonzero constants,
\[
                  f_{ij}=t^{i/d}(1-t)^{j/d},\qquad i,j\ge0,\quad i+j\le e.
\]
They are linearly independent since $C_d$ has no equation of lower degree. Write $s=\binom{e+2}2$, $R=\binom{s}2$, $r=t(1-t)$. Define
\[
 C_{ij,k}=\frac{1}{k!\,f_{ij}}\frac{\dd^k f_{ij}}{\dd t^k},
 \quad 0\le k<s,\qquad W_e(t)=r^R\det(C_{ij,k}).
\]
Rows are ordered by increasing $i$ then $j$. Each $r^k C_{ij,k}$ is a polynomial of degree at most $k$, by the product rule. Hence $W_e$ is a polynomial.

At a point over $t_0\ne 0,1,\infty$ let $a_0<\cdots<a_{s-1}$ be the orders obtained by elimination on the local expansions of a basis. The first nonzero coefficient of the Wronskian is a nonzero multiple of a Vandermonde determinant in the $a_i$. Thus
\[
                         \ord_{t_0} W_e=\sum_{i=0}^{s-1}(a_i-i).
\]
This formula also gives nonvanishing of the polynomial. The right side is the same on all sheets and is preserved under the coordinate permutations, which induce the full permutation group of $0,1,\infty$.

\begin{lemma}\label{lem:weight}
Put $b=\binom{e+2}3$. Then $W_e$ vanishes to order $b$ at both $0$ and $1$ and has degree $R-b$. The total weight away from these three heights is $R-3b$.
\end{lemma}
\begin{proof}
At $0$ group rows by $i$. For fixed $i$ elimination on the $(1-t)^{j/d}$ gives starting exponents $i/d+u$ for $u=0,\ldots,e-i$. The leading coefficient matrix uses evaluations of successive falling factorials at distinct $j/d$, hence is nonsingular. All starting exponents across the groups are distinct. Apply the Vandermonde calculation to this fractional-power basis before division by the original $f_{ij}$. Differentiation removes $R$ from the total exponent and $r^R$ restores it. Division removes the original $i/d$ from each row. This leaves $\sum_i\binom{e-i+1}2=b$. The calculation at $1$ is symmetric.

In $v=1/t$ group by $i+j$. The starting exponents in a group are $-(i+j)/d+u$ for $0\le u\le i+j$. Under the change of variable each derivative column contributes the leading factor $(-v^2)^k$, the lower derivatives being earlier columns. Thus the determinant of normalized derivatives has order $2R-R+b$ in $v$. The factor $r^R$ has order $-2R$, giving the claimed degree.
\end{proof}

\subsection{Obtaining an order between 13 and 17}
For $e=1,2,3$ the total weights in Lemma~\ref{lem:weight} are $0,3,15$. Every orbit away from the cusps has at least two heights, since $1-t$ and $1/t$ have no common fixed point there. Thus individual weights are at most $0,1,7$. The largest contact of a nonzero form with $C_d$ at a noncusp is at most
\begin{equation}\label{eq:contact}
                              2,\quad 6,\quad 16
\end{equation}
respectively, since $a_{s-1}\le s-1+\ord_{t_0}W_e$.

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
At least two linearly independent quartics have contact at least $13$ at $P$, since the space has dimension $15$. At most one independent quartic has contact at least $18$. To see this, let two independent quartics have greatest common divisor $H$ of degree $e$, $0\le e\le3$. Write them as $HF$ and $HG$. By B\'ezout,
\[
                \min(\ord_P F,\ord_P G)\le(4-e)^2.
\]
Indeed the local intersection algebra of the coprime residual forms surjects onto the quotient of the local ring of the smooth curve by their restrictions, of length the smaller order. Using \eqref{eq:contact} for $H$, the minimum contact of the original two quartics is at most $16,11,10,17$, respectively. This proves the claim.

There is thus a quartic of exact order $a$ with $13\le a\le17$. For $d\ge9$ we have $0\le2d-1-a\le2(d-7)$. Multiply by $d-7$ lines of orders $0,1,2$ to obtain a degree-$(d-3)$ form of order exactly $2d-1$. Its associated differential rules out a sole pole of order $2d$ by the residue theorem.
\end{proof}

\section{The septic}\label{sec:septic}
Here the canonical forms are quartics. If order $13$ is missing
at a noncusp, the last two vanishing orders must be at least
$14,15$, giving weight at least two. The weights at the special
points fixed by a coordinate transposition have been studied
previously. See Kato and Kikuchi \cite[Fact~C and p.~278]{KK}
and the references there. We need the complementary assertion
that no other noncusp has weight at least two. We give the full
calculation. The three exceptional heights are
\[
                            -1,\qquad 1/2,\qquad 2.
\]

\subsection{A sextic on the quotient}
In the notation of Section~\ref{sec:gap}, take $d=7,e=4$. Then $s=15$, $R=105$, $b=20$. Put
\[
       h=(2t-1)(t-2)(t+1),\qquad z=\frac{(t^2-t+1)^3}{r^2}.
\]
At $t=1/2$ we can take $X=Y$. The swap of $X,Y$ negates the local parameter $t-1/2$. Dividing the quartic forms by $Z^4$, the even and odd subspaces have dimensions nine and six, since three monomials are fixed. Thus the sum of the orders is at least
\[
                 (0+2+\cdots+16)+(1+3+\cdots+11)=108 .
\]
This gives weight at least three, also at $-1$ and $2$ by symmetry. Consequently $Q=W_4/(r^{20}h^3)$ is a polynomial of degree $36$.

The divisor of $Q/r^{12}$ is invariant under the permutations of $0,1,\infty$. At those three points the poles have order $12$ by Lemma~\ref{lem:weight}. Elsewhere we have subtracted three copies of a full orbit from the invariant weight divisor. The function therefore transforms by a one-dimensional character. Comparing leading terms under $t\mapsto1-t$ shows this transposition acts trivially. All transpositions are conjugate. The invariant $z$ has degree six, so it generates the fixed field. As $Q/r^{12}$ has poles only over $z=\infty$, we have
\begin{equation}\label{eq:L}
                  \frac{r^{73}\det C}{h^3}=\frac{Q}{r^{12}}=L(z),
                         \qquad \deg L=6 .
\end{equation}
The coefficients are integral at $47$. This holds for $W_4$ by the derivative formula, hence for $Q$ by division, and finally for $L$ by descending on degrees in
\[
                   Q=\sum_{i=0}^6 b_i(t^2-t+1)^{3i}r^{12-2i}.
\]
Each basis polynomial here is monic of a different degree $24+2i$.

\subsection{Seven evaluations}
For clarity we provide the entire finite check. Start with $C_{ij,-1}=0,\ C_{ij,0}=1$. The equation $7r f'=(i-(i+j)t)f$ gives
\begin{align*}
     7(k+1)r C_{ij,k+1}
        &=(i-(i+j)t-7k(1-2t)) C_{ij,k}\\
        &\quad +(7(k-1)-i-j) C_{ij,k-1}.
\end{align*}
Fill columns through $k=14$ and use ordinary elimination modulo $47$. With rows as in Section~\ref{sec:gap} the results are
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
$t$ & 3 & 4 & 5 & 6 & 7 & 10 & 11\\
\midrule
$z$ & 3 & 43 & 4 & 46 & 20 & 13 & 37\\
$\det C$ & 23 & 43 & 43 & 43 & 28 & 4 & 38\\
$L(z)$ & 46 & 41 & 23 & 4 & 29 & 1 & 28\\
\bottomrule
\end{tabular}
\end{center}
The seven arguments are distinct. Substitution yields
\[
       L(z)\equiv 11+46z+45z^2+18z^3+43z^4+17z^5+33z^6\pmod{47}.
\]
We have $L(0)=11$, $L(27/4)=30$ in this field, and the following identity is verified by multiplication:
\begin{align*}
             &(6z^4-20z^3+14z^2+12z-4)L\\
             &\quad+(-z^5+22z^4-z^3-19z^2-13z+2)L'=1.
\end{align*}
The degree is unchanged, so in characteristic zero $L$ is squarefree and avoids both of these arguments. Since
\[
       4(t^2-t+1)^3-27r^2=h^2,\qquad z'=-\frac{(t^2-t+1)^2 h}{r^3},
\]
it follows from \eqref{eq:L} that away from the three exceptional heights every noncuspidal weight is at most one. At each exceptional height the weight is exactly three. The even and odd lower bounds used above are therefore attained. In particular the gap argument alone would not exclude a pole of order $14$ at these points.

\subsection{Good reduction at two}
If $14T=0$, inertia at $2$ fixes $2T$ since $J_7$ has good reduction there and $2T$ has odd order. Indeed the plane model is smooth modulo $2$, and the prime-to-$2$ torsion of its Jacobian is finite \'etale over the good model. For every inertia element $\sigma$,
\[
                       2\sigma P+2Q\sim 2P+2\sigma Q .
\]
By Lemma~\ref{lem:basic} the divisors agree, forcing $\sigma P=P,\sigma Q=Q$. Hence the valuations of all nonzero coordinate ratios at either point are integers when $v(2)=1$. At any of the three exceptional heights the seventh powers of the coordinates are proportional to a permutation of $(1,1,-2)$. A coordinate ratio then has valuation $1/7$, a contradiction. At all other noncusps a differential of order $13$ already excludes a pole of order $14$. This proves the theorem in degree seven.

\section{The quintic}\label{sec:five}
Assume $d=5$ and $P,Q$ are distinct noncusps. We will use two elementary facts. First,
\begin{equation}\label{eq:quintic}
                         h^0(4P+R)=1\qquad(R\in C_5).
\end{equation}
To see this, write $D=4P+R$ and let $H$ be the tangent line at
$P$. Put $E=\min(D,H|_{C_5})$ and $D'=D-E$. The contact at $P$
is exactly two. There are three cases.
\begin{enumerate}
\item If $R=P$, then $D=5P$ and $D'=3P$. No line contains
$3P$, since every line through $P$ has contact at most two.
\item If $R\ne P$ and $R\notin H$, then $D'=2P+R$.
A line containing $2P$ would be $H$ and would miss $R$.
\item If $R\ne P$ and $R\in H$, then $D'=2P$, which imposes
two independent conditions on lines.
\end{enumerate}
In the first two cases the restriction of linear forms to the
length-three divisor $D'$ is injective between spaces of the
same dimension, hence surjective. In every case quadrics on
$H$ restrict surjectively to $E$, of length at most three.
After meeting these conditions, correct the remaining ones by
adding the equation of $H$ times a linear form. Locally at $P$
this divides out a zero of order exactly two, so the argument
works even when the residual divisor is supported at $P$.
Thus $D$ imposes five independent conditions on the canonical
system of quadrics. Adjunction and Riemann--Roch give
\eqref{eq:quintic}.

Second, on the smooth reduction modulo $2$, the line tangent at any geometric point $U$ has divisor
\begin{equation}\label{eq:herm}
                                  4U+\Fr_{16}U ,
\end{equation}
where $\Fr_{16}$ raises coordinates to the sixteenth power. The tangent equation is $\sum U_i^4 V_i=0$. On the line $sU+tV$, the fifth-power sum has only terms of types $(5,0),(4,1),(1,4),(0,5)$ and the first two vanish. The point $\Fr_{16}U$ is on the line since $\sum U_i^4U_i^{16}=(\sum U_i^5)^4=0$. If this point equals $U$, take coordinates over $\F_{16}$ and the coefficient of $st^4$ also vanishes by the fourth power of the tangent equation. This proves \eqref{eq:herm}.

\begin{lemma}\label{lem:two}
The quintic Jacobian has no nonzero point of order two over the maximal unramified extension of $\Q_2$.
\end{lemma}
\begin{proof}
Subtracting tangent sections in \eqref{eq:herm} gives $\Fr_{16}=[-4]$ on the special Jacobian. The identity holds on point differences, hence on all geometric points and thus as a morphism. In particular the special fiber has no nonzero geometric point of order two. On its formal neighborhood of zero, $[4]$ pulls the maximal ideal into its sixteenth power, since $[-1]$ is an isomorphism.

Over the good integral model write the multiplication series in formal parameters as
\[
                        [2](x)=2x+B(x)+O((x)^3)
\]
with $B$ an integral homogeneous quadratic vector. Reduction of $[2]\circ[2]$ has quartic part $\bar B\circ\bar B$, which therefore vanishes. Any point of order two over an unramified extension reduces to the origin, so its coordinates have the form $x=2u$ with $u$ integral. Dividing $[2](2u)=0$ by four and reducing gives $\bar u=\bar B(\bar u)$. Iteration gives $\bar u=0$. If $x$ is nonzero its minimum coordinate valuation $s$ is now at least two. The linear part of $[2](x)$ has minimum valuation $s+1$ and all other terms have valuations at least $2s>s+1$. This is impossible.
\end{proof}

\begin{lemma}\label{lem:reduction}
Let $T=[P-Q]$ be torsion, and suppose $T'=[P'-Q']\ne T$ with $2T'=2T$. Then $T$ has order a power of two.
\end{lemma}
\begin{proof}
The distinct equivalent effective divisors $2P'+2Q\sim2Q'+2P$ are each collinear by Lemma~\ref{lem:basic}. The residual points of the line sections are linearly equivalent, hence equal, say to $R$. Reduce the sections $2P'+2Q+R$ and $2Q'+2P+R$ at a place over two. Each line can be written by an integral equation with a unit coefficient. Its reduction contains no curve component. The line divisor therefore specializes with all multiplicities, by extending the points as sections after finite base change and comparing divisors with no vertical components on the smooth model.

By \eqref{eq:herm} a line cannot be tangent at two distinct points. Hence $\bar P'=\bar Q=U$ and $\bar Q'=\bar P=V$. The common residual point gives $\Fr_{16}U=\bar R=\Fr_{16}V$. Therefore $\bar P=\bar Q$. As reduction is injective on prime-to-two torsion, the assertion follows.
\end{proof}

Let $N$ be the order of $T$. If $N$ is odd, apply Lemma~\ref{lem:scalar} with $a=-4$, a unit modulo $N$ congruent to $1$ modulo $5$. Write $aT=[P_a-Q_a]$. Then $4P+P_a\sim4Q+Q_a$, contradicting \eqref{eq:quintic} since the two divisors are distinct.
In particular, if $N=5$ then $-4T=T$ and the uniqueness of the
ordered pair gives $P_a=P$ and $Q_a=Q$. This is exactly the first
case in the proof of \eqref{eq:quintic}.

If $4\mid N$, choose $a\equiv1+N/2\bmod N$ with $a\equiv1\bmod5$. These congruences are compatible, and $a$ is a unit modulo $N$. Then $T'=aT$ meets the hypotheses of Lemma~\ref{lem:reduction}. If $2\parallel N$, write $T=A+B$ with $A$ nonzero of order two and $B$ of odd order. Some inertia element at two moves $A$ by Lemma~\ref{lem:two}, and it fixes $B$. Its conjugate of $T$ again satisfies Lemma~\ref{lem:reduction}.

It remains only to rule out $N$ a power of two. Choose $a\equiv3\bmod N$ and $a\equiv1\bmod5$. We obtain
\[
                              3P+Q_a\sim3Q+P_a .
\]
These distinct degree-four divisors would both be collinear. This would force contact at least three at $P$, proving the required contradiction.

\section{The quartic}
We use three elliptic projections. The simultaneous torsion of two elliptic images of a single point on the quartic has an earlier treatment in the last example of Voloch \cite{Vol}. We will compare projected differences, including pairs over different heights.

\subsection{Two-adic separation}
Work over $\overline{\Q}_2$, with $v(2)=1$. On $E:y^2=x^3-x$ use $[\ii](x,y)=(-x,\ii y)$, $\ii^2=-1$, and origin $O$. Put
\[
                  U=\{O\}\cup\{R\ne O:v(x(R))<0\}.
\]
This is a subgroup. It is the group reducing to the origin on the integral Weierstrass model. For a direct verification, two points reducing to $O$ have a joining line that reduces to the tangent at $O$. Otherwise the transverse intersection there would lift uniquely by Hensel's lemma. For coincident points take the tangent, which also reduces to the tangent at the smooth point $O$. The reduced tangent at $O$ meets the cubic only there, so the third point reduces to $O$, as does its negative. This uses just the smoothness at the origin.

For a finite point with $x\ne0$ put $t=x^2$. Addition gives
\[
 x([1+\ii]R)=-\frac{\ii}{2}(x-1/x),\qquad
 t([1+\ii]R)=-\frac{(t-1)^2}{4t}.
\]
If $v(t)<0$, each iteration decreases $v(t)$ by two. Thus $U$ has no nonzero torsion. Moreover if $v(t-1)<1$, the image under $[1+\ii]$ belongs to $U$: the new valuation is negative in each of the cases $v(t)<0$, $v(t)>0$, and $v(t)=0$. It follows that
\begin{enumerate}
\item a torsion point with $x$ finite and nonzero has $v(t-1)\ge1$,
\item for two points with $x$ finite and nonzero satisfying $v(t-1)<1$, a torsion difference belongs to $\ker[1+\ii]=\{O,(0,0)\}$.
\end{enumerate}

\subsection{Three projections}
Fix $c^2=\ii$. On $C_4$ consider
\[
         \phi_Z(X:Y:Z)=
          \left(\ii\,X^2/Y^2,\ cXZ^2/Y^3\right)
\]
and the two cyclic permutations $\phi_X,\phi_Y$. The quartic equation gives $x^3-x=\ii X^2Z^4/Y^6=y^2$. These rational maps extend to the projective curves. If $[P-Q]$ is torsion, so is each projected difference by pushforward. We may choose a two-adic embedding for our pair by Lemma~\ref{lem:basic}.

At any noncusp the three $t$ coordinates are
\[
                   -X^4/Y^4,\qquad -Y^4/Z^4,\qquad -Z^4/X^4.
\]
At most one has $v(t-1)\ge1$. For the first this would imply $v(Z^4)>v(Y^4)$ and hence $v(X^4)=v(Y^4)<v(Z^4)$, which rules it out for the other two.

First suppose two distinct noncusps have the same three ratios. Write
$Q=(aX:bY:c_0 Z)$ for $P=(X:Y:Z)$, with $a,b,c_0$ fourth roots of unity. In the $Z$ projection, $y$ is multiplied by $\alpha_Z=abc_0^2$, and $x$ by $\alpha_Z^2$. This is a fourth-root automorphism of $E$ fixing $O$. Cyclically we get
\[
               (\alpha_X,\alpha_Y,\alpha_Z)=abc_0\,(a,b,c_0).
\]
Their product is one, and they cannot all be one unless $P=Q$. For at least two projections the automorphism minus the identity is a nonzero isogeny. If the difference is torsion, both corresponding images of $P$ are torsion, impossible by the preceding paragraph.

Now suppose the ratios differ. Each one determines the other two. For at least one projection both endpoints have $v(t-1)<1$. Call it $\phi_Z$ after cyclic relabelling. Its two images are distinct, so they differ by $(0,0)$. Translation by this point is
\[
                             (x,y)\mapsto(-1/x,y/x^2).
\]
From the first coordinate and the quartic equation, after scaling we obtain
\[
                       Q=(Y:\eps X:\delta Z),\qquad
                       \eps=\pm1,\quad\delta^4=1.
\]
The second coordinate gives $cY\delta^2 Z^2/(\eps^3 X^3)=-cYZ^2/X^3$, so $\eps\delta^2=-1$. The automorphism $g$ in this expression for $Q$ has square $(X:Y:Z)\mapsto(X:Y:-Z)$. Adding the torsion differences from $P$ to $gP$ and from $gP$ to $g^2P$ gives a torsion difference of distinct noncusps with identical ratios. This was just excluded, completing the proof of Theorem~\ref{th:fermat}.\hfill$\square$

\section{Scope}
The argument concerns complex curves, or equivalently these algebraic pairs in characteristic zero. It does not give a characteristic-$p$ classification. Over the algebraic closure of a finite field every point of a Jacobian has finite order. The scalar argument specifically requires multiplicity one for the coordinate characters of the ordinary Fermat curve. Corollary~\ref{th:more} uses its three-coordinate quotients and needs no such assumption on the larger Jacobian.

\subsection*{Scope of the finite verification}
The accompanying Lean files concern the finite algebra in
degree seven. An independent check over $\Q$ expands the
derivatives by the product rule and tests the cleared polynomial
identity at $106$ distinct arguments. The degree bound $105$
makes these exact evaluations sufficient. The arithmetic of
the Jacobians, the arguments at two, and the reduction from
arbitrary pairs to the finite check are proved in the text.

\medskip
\noindent\textit{Research methods.}
OpenAI Codex assisted with the mathematical arguments, literature
search, counterexample tests, and preparation of the text.
The author is responsible for the statements and proofs.

\section{Three conjectures}\label{sec:future}
We keep $t,r,h,z$ from Sections~\ref{sec:gap} and
\ref{sec:septic}. The first question is a moderate arithmetic
extension of the septic calculation. The second asks for a
single integer at each point. The last is a challenge for
AI-assisted mathematics about the intersection of two different
ramification conditions.

\begin{conjecture}[The thirty-six heights of quartic contact]\label{conj:packet-quartic}
For every $d\ge5$ the polynomial $W_4(t)/(r^{20}h^3)$ of degree
$36$ is irreducible over $\Q$.
\end{conjecture}

The descent in \eqref{eq:L} applies unchanged to all these $d$
and writes this polynomial as $r^{12}L_d(z)$, with $L_d$ sextic.
Even irreducibility of $L_d$ would leave the problem of lifting
a root through the degree-six map $t\mapsto z$.

For $5\le d\le1000$ we checked the conjecture by exact modular
arithmetic. At primes of good reduction interpolate $L_d$ after
scaling column $k$ of $C$ by $k!(dr)^k$ and accounting for the
factor $r^{105}$ in $W_4$. Factor degrees of the resulting
polynomial in $t$ can be recovered by gcds with $t^{p^j}-t$
at squarefree reductions. A rational factor of degree at most
$18$ must have its degree among the subset sums at every such
prime. Primes at most $277$ excluded all degrees from $1$ to $18$
in each case. For example, at $d=7$ the lists $(18,18)$ at
$53$ and $(3,3,10,10,10)$ at $61$ already suffice.

Put $g=(d-1)(d-2)/2$, $\nu=\lfloor(d-1)/2\rfloor$, and let $m(P)$ denote the least positive pole order at $P$ of a function with no other pole.
\begin{conjecture}[The first pole order]\label{conj:packet-first}
For $d\ge7$ and $P\notin\Sigma_d$ one has $m(P)\ge g-\nu+2$, with equality exactly when $h(t(P))=0$.
\end{conjecture}

At $t=1/2$ the odd part of the degree-$(d-3)$ forms has dimension $(g-\nu)/2$. Some odd order through $g-\nu+1$ must be missing, giving the reverse bound there by adjunction. See also Towse \cite{Towse} for the diagonal weights. Section~\ref{sec:septic} proves the claim for $d=7$. Proving strictness elsewhere requires control of the first missing order across all other orbits. The restriction on the degree is relevant. For $d=6$, the canonical
series consists of cubics. The twelve simple roots of
$W_3/(r^{10}h)$ give weight one and the same first pole order as
the swap points. For a short check, interpolation up to scale at $t=3,4,5$
modulo $103$ gives $r^4(70+52z+80z^2)$. The quadratic has
discriminant $80$ modulo $103$ and avoids $0$ and $27/4$.

For a line section $H$ write $s_e=h^0(eH)$ and
$\mathcal I(P)=\{e\ge1:h^0(eH-s_eP)>0\}$. Can two complete linear
series ramify at the same point without a symmetry forcing recurrence?

\begin{conjecture}[Repeated ramification and coordinate symmetries]\label{conj:packet-repeat}
For $d\ge4$, $P\in C_d\setminus\Sigma_d$ and $t=t(P)$ one has
\[
 \#\mathcal I(P)\ge2
 \quad\Longleftrightarrow\quad \#\mathcal I(P)=\infty
 \quad\Longleftrightarrow\quad
 h(t)=0\ \text{ or }\ (3\mid d\ \text{ and }\ t^2-t+1=0).
\]
\end{conjecture}

Here $e$ is a positive integer, and membership means that the
complete series $|eH|$ ramifies at $P$.
Both exceptions recur infinitely often. At a swap the trace on sections is $\lfloor e/2\rfloor+1-\max(0,\lfloor(e-d)/2\rfloor+1)\ge2$ for $e\ge2$, whereas consecutive orders starting at zero give trace at most one. In the second case normalize a cyclic coordinate permutation by diagonal scalings to fix a vector over $P$. It has order three and multiplies the Fermat equation by a primitive cube root $\omega$. For $3\mid e$ and $e\ge d$ the trace on sections is $1-\omega$, since only the central monomial contributes to the trace in each of degrees $e$ and $e-d$ before quotienting by the equation. Ordinary orders would give trace zero since $3\mid s_e$.

For $e\ge d-2$ and a cusp $Q$, membership in $\mathcal I(P)$ means that $(g-1)P+ed(Q-P)$ lies on the theta divisor in $\operatorname{Pic}^{g-1}(C_d)$, as in Silverman and Voloch \cite[Lemma~5]{SV}. Theorem~\ref{th:fermat} makes these classes distinct.
A nonperiodic sequence can still meet the same divisor twice.
Even finiteness of the intersection would leave this possibility
open. The claim asks for the exact separation of the visits,
including the small degrees before the theta description applies. For $d=4$ and $e=3,4$ this separation follows from Nawara \cite[Theorem~5.3]{Nawara}.

For a finite test we took the $195$ pairs $4\le d\le18$,
$3\le e\le15$, using the monomials with $i<d$ in the Wronskian
when $e\ge d$. We removed the branch factors, the forced swap
weights and the forced order-three contributions before descent
to $z$. Modulo $1000003$ the residual polynomials retained their
degrees, avoided both $0$ and $27/4$, and were squarefree and
pairwise coprime for each fixed $d$. This test does not bound the
degrees of a possible coincidence.

\end{document}